\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage[bookmarksnumbered,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{153949}
\definecolor{accent}{HTML}{086358}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,
pdfauthor={coharuhi},
pdftitle={Adjacent collapse for bounded induction and the linear-time hierarchy},
pdfsubject={Finite axiomatizability of bounded arithmetic},
pdfkeywords={bounded induction, linear-time hierarchy, finite axiomatizability, Lean}}
\newcommand{\T}{I\Delta_0}
\newcommand{\IE}{IE_r}
\newcommand{\LinH}{\mathrm{LinH}}
\newcommand{\N}{\mathbb N}
\newcommand{\bx}{\bar x}
\newcommand{\bw}{\bar w}
\newcommand{\sh}[1]{\par\addvspace{.55\baselineskip}\noindent
  \textbf{\color{accent}#1.}\nobreak\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\color{ink}\LARGE Adjacent collapse for bounded induction\\[4pt]
and the linear-time hierarchy\par}
\medskip
{\large coharuhi\par}
\smallskip
{\small 22 December 2026}
\end{center}
\begin{abstract}
Suppose that induction for bounded existential-first formulas with
$r$ alternating blocks implies induction with $r+1$ blocks, where
$r\ge1$. We prove that $IE_r=I\Delta_0$ and that every bounded
formula is then provably equivalent to a Boolean combination of
$E_{r+2}$ formulas. Consequently, if the linear-time hierarchy does
not collapse, $I\Delta_0$ has no finite axiomatization. This answers
a conditional question of Wilkie. The proof uses a generated
substructure to obtain a fixed number of witness attempts and adapts
Buss's advice argument to keep the advice linear in the input length.
We formalize the semantic induction theorem and the arithmetic form
of the conditional result in Lean.
\end{abstract}

\section{Two consequences of adjacent equality}\label{sec:intro}

Paris and Wilkie asked whether $I\Delta_0$ is finitely axiomatizable.
Wilkie also asked whether a negative answer follows from noncollapse
of the linear-time hierarchy $\LinH$. Clote and Kraj\'i\v cek record
these as separate problems \cite[\S1.1, Problem~A, and \S1.2,
Problem~5]{CK}. We answer the second and leave the first unresolved.

Work in $0,1,+,\cdot,\le$ over the finite axioms of a discretely
ordered commutative semiring with least element zero and
$x\le y\Rightarrow\exists z\,(x+z=y)$. Write $E_r,U_r$ for the
bounded prenex classes with $r$ alternating blocks, starting
existentially and universally, respectively. A block has arbitrary
fixed finite width. We allow padding by unused variables.
Write $\IE$ for induction for $E_r$ formulas and $\T$ for induction
for all bounded formulas. Both schemes allow parameters. Equality
of theories means equality of deductive closures.

\begin{theorem}\label{main}
Let $r\ge1$. If $\IE\vdash IE_{r+1}$, then $\IE=\T$.
Moreover, for every bounded formula $A(\bx)$ there is a Boolean
combination $B(\bx)$ of $E_{r+2}$ formulas such that
$\IE\vdash\forall\bx\,(A(\bx)\leftrightarrow B(\bx))$.
In particular, one can take an $E_{r+3}$ definition.
\end{theorem}

In particular, $IE_1=IE_2$ would already give $IE_1=\T$.
Wilkie's question requires the formula bound only in $\N$.

\begin{corollary}[Wilkie's conditional question]\label{wilkie}
If $\LinH$ does not collapse, then $\T$ is not finitely axiomatizable.
\end{corollary}

\begin{proof}
Let a finite list $\Gamma$ of arbitrary first-order sentences
axiomatize $\T$ over the base. By bounded prenexing, the union of the
positive levels entails $\Gamma$. Compactness and finiteness give
$r=n+1$ with $\IE\models\Gamma$, so $\IE\models IE_{r+1}$
(\texttt{cutoff}, \texttt{finiteNext}).

Apply \texttt{collapseAt} in $\N\models\IE$. Every bounded formula
has an $E_{r+3}$ definition there with the same free variables.
Thus \texttt{wilkieEquality} gives $\Delta_0(\N^k)=E_d(\N^k)$
without parameters for every arity $k$, with one $d=n+4$.
This completes the arithmetic step checked in Lean
(Section~\ref{sec:status}). The unary equality implies collapse
of $\LinH$ \cite[\S3.2, p.~21]{K}.
\end{proof}

\pagebreak[3]
\sh{Why a uniform block bound suffices}
Bennett \cite{Bennett} identified
$\Delta_0(\N)$ with the rudimentary predicates, and Wrathall
\cite{Wrathall} identified the latter with $\LinH$ on binary inputs.
See Kraj\'i\v cek \cite[Theorems 3.2.3 and 3.2.5]{K}.
For clarity, the passage from a fixed block bound to a fixed machine
level does not require deterministic linear-time multiplication.
The graphs of $+$ and $\cdot$ are fixed rudimentary relations.
To evaluate an open matrix, guess all intermediate term values and
check the gates using those two relations and comparisons. A universal
choice of one gate suffices for the checks. The values have linearly
many bits in the input length, with a constant depending on the
formula. This gives a common alternation bound for open matrices.
Each preceding arithmetic block adds at most one block of choices
of linearly many bits, with the old bounds enforced by guards.

The distinction between blocks and individual variables matters.
Wilkie and Woods separate the classes obtained by limiting the
\emph{total} number of quantifiers and bounding each by the input
\cite[Theorem 3.2.10]{K}. Here both the number of variables per
block and the degrees of the polynomial bounds may depend on $A$.

\sh{Precedents and the linear bound}
For the polynomial hierarchy, Kraj\'i\v cek, Pudl\'ak and Takeuti
obtained collapse from $T_2^i=S_2^{i+1}$ for $i\ge1$ by interactive
witnessing \cite[Theorems A and B]{KPT}. Buss and, independently,
Zambella related collapse of Buss's theories to \emph{provable}
collapse of the polynomial hierarchy \cite{Buss,Zambella}.
The direct model for our argument is Buss's proof, including
the passage from advice on an interval to induction and the
Boolean bound \cite[Lemmas 2--5 and Theorems 6--7]{Buss}.

In response to Erfan Khaniki's question on MathOverflow \cite{Khaniki},
Emil Je\v r\'abek identified the obstacle to transferring the original
advice construction and raised the possibility of adapting Buss's proof
\cite{Jerabek}. The construction in \cite[Lemma 2.2, pp.~148--149]{KPT}
can store $O(n)$ tuples of questions and witnesses. Even with
$O(n)$ bits per tuple, the resulting bound is quadratic.
A fixed tuple of polynomially bounded integers gives just $O(n)$
bits when the input has $n$ bits.

We work with one bounded relation at a time.
Sections~\ref{sec:game} and~\ref{sec:terms} obtain the required
\emph{constant} number of attempts. Failure would make the standard
cut definable at level $E_{r+1}$ in a model of $\IE$. Sections
\ref{sec:suffix} and~\ref{sec:global} use Buss's method to choose
one suffix of questions for an entire box and then eliminate it.
Section~\ref{sec:finite} relates the result to finite axiomatizability.
Section~\ref{sec:status} specifies what is checked in Lean.

\section{Witness attempts on a box}\label{sec:game}
For Sections~\ref{sec:game}--\ref{sec:global}, fix $r\ge1$ and assume
$\IE\vdash IE_{r+1}$. Write $[b]=\{x:x<b\}$ in any model of $\IE$,
where $b\ge2$ may be nonstandard. Tuple lengths, formulas and numbers
of attempts are standard. We abbreviate coordinatewise bounds by
$\bx<b$.

Fix a $U_r$ relation $R(\bx,\bw)$ with $\bx\in[b]^d$ and
$\bw\in[b]^e$, where $d,e\ge1$. We allow $b$ as a public parameter
in $R$ and usually suppress it. Extra parameters can be included as
question coordinates. Call $\bw$ a correct answer to $\bx$ if
$R(\bx,\bw)$ holds. We seek an $E_{r+1}$ definition of the complement
of
\[
                        S_b(\bx)\equiv\exists\bw<b\ R(\bx,\bw)
\]
on the whole box, using a fixed number of additional parameters
bounded by a polynomial in $b$.

\sh{The game}
We adapt the sequence of attempts in \cite[Lemma~2]{Buss}.
Give the solver all $m$ questions in advance. At step $j$ the solver
has also seen correct answers to questions $0,\ldots,j-1$.
It offers a fixed finite list of proposed answers to question $j$.
The solver wins if at least one proposal is correct at its own step.
The proposals are given by terms in the expansion below.
They cannot depend on the supplied answer to the current question
or on any later answer. The guarantee is required for
\emph{every} full list of correct question--answer pairs.

\sh{The expansion}
In each model of $\IE$ add functions selecting the least and greatest
$x\le a$ satisfying an $E_r$ formula with parameters, returning zero
on the empty set. Only formulas of the original language are used
to index the new functions. For a nonempty set lacking a
greatest member, the predicate
\[
               \exists y\le a\ (x\le y\ \land\ \psi(y))
\]
would contain zero, be progressive and fail at $a+1$. For a least
member reverse the interval, using a bounded existential and $x+y=a$.
Division with remainder by a positive $d$ follows by maximizing
$q\le a$ subject to $qd\le a$. Include division, remainder and
nonnegative difference with zero defaults where needed.

Write $D_{r+1}$ for predicates admitting both $E_{r+1}$ and $U_{r+1}$
definitions over $\IE$. Each fixed expanded term has a polynomial
value bound and a $D_{r+1}$ graph. For a single choice function,
extremality uses Boolean combinations of $E_r$ formulas. For a
composition, existentially supply all intermediate values with their
polynomial bounds. Totality and uniqueness allow the same construction
for the complement by requiring a different final value. More generally,
substituting these terms into a $D_{r+1}$ predicate preserves that
class. Supply the intermediate values followed by either the predicate
or its negation, using an $E_{r+1}$ definition in each case.

\sh{Bounds and blocks}
A fixed bounded prefix can be played in a common box. Bound the
first variables by a polynomial in the free inputs, substitute
majorants in each successive term bound, and take a common upper
bound. Keep the original bounds as guards, using conjunction at
existential moves and implication at universal moves. Choosing a
nonempty outer box lets us move the guards into the matrix even
when a guarded range is empty. Renaming variables and merging like
blocks now gives closure of each prenex class under finite conjunction
and disjunction. Strict bounds can be written using inclusive bounds
and guards.

\section{Finite attempts from a generated substructure}\label{sec:terms}
The construction follows the model-theoretic proof of the KPT
witnessing theorem \cite[Lemma~1.1 and Proof~II of Theorem~A]{KPT}.
There too, closure under witness functions preserves a fragment
of induction and compactness rules out failure of every finite list.
Here we need a contradiction available in $IE_{r+1}$ without assuming
that arbitrary long lists of witnesses can be coded. We use induction
on the length of a prefix that admits an answer table.

\begin{lemma}\label{games}
For some $m\ge1$ there is, at each $j<m$, a finite list $L_j$ of
tuples of expanded terms in
\[
                  b,\bx_0,\ldots,\bx_{m-1},\bw_0,\ldots,\bw_{j-1}.
\]
Put $G_j=\bigvee_{\tau\in L_j}(\tau<b\land R(\bx_j,\tau))$.
Then $\IE$ proves, for all questions and answers in the box,
\begin{equation}\label{eq:game}
           \bigwedge_{j<m}R(\bx_j,\bw_j)
                      \ \longrightarrow\ \bigvee_{j<m}G_j .
\end{equation}
Each $G_j$ belongs to $D_{r+1}$.
\end{lemma}

\begin{proof}
The complexity claim follows from Section~\ref{sec:game}, since
$U_r\subseteq D_{r+1}$. Suppose no such lists exist.

\sh{Fixed-length tables}
We use G\"odel's $\beta$-function coding \cite{Godel}. The $i$th
entry of a table $C$ is its remainder modulo $q_i=1+(i+1)D$.
We record the exact amount of coding needed. For standard $h\ge1$
let $D\ge b$ be divisible by $h!$. Given $v_0,\ldots,v_{h-1}<b$,
we can construct $C<(1+hD)^h$ with these entries.

For $k\ne i$ below $h$, take an inverse $u_{ki}$ of $q_k$ modulo
$q_i$ by the rule
\[
                 u_{ki}\equiv (i+1)^2\,D/(k-i) \pmod{q_i}.
\]
Indeed $q_k\equiv(k-i)D$ and $(i+1)D\equiv-1$ modulo $q_i$.
The division of $D$ by $|k-i|$ is exact. A negative representative
$-c$ can be written as $(q_i-1)c$ modulo $q_i$. Thus all operations
use nonnegative elements. Put
\[
       e_i=\prod_{\substack{k<h\\k\ne i}}q_k u_{ki},
       \qquad C_0=\sum_{i<h}v_i e_i .
\]
The selector $e_i$ has residue one at $i$ and zero at all other
rows. Reducing $C_0$ modulo $\prod_{i<h}q_i$ gives the required $C$.
These are fixed finite calculations in the base with division.
When $D=h!b$, the divisions inside $e_i$ can be cancelled in
advance, so $C_0$ is an ordinary term. Use a table per coordinate
for tuples.

\sh{The demands}
In the expanded language name public data
$p=(b,n,D,H,\bar X)$, including question tables $\bar X$.
Require $b\ge2$, $D\ge b$ and, for every standard $h\ge1$,
\[
                     n>h,\quad h!\mid D,\quad H\ge(1+hD)^h.
\]
At every standard $j$ name a correct answer $\bw_j$ in the box to
the decoded question, also required to be in the box. Demand that
\emph{no} tuple of expanded terms in $p,\bw_0,\ldots,\bw_{j-1}$
gives an in-box correct answer to this question. These demands
range over standard terms in the fixed expansion.

\sh{Finite satisfiability}
Given finitely many demands choose standard $m$ larger than all the
indices and lengths mentioned. Substitute $n=m$, $D=m!b$ and
$H=(1+mD)^m$, using the table terms above for $\bar X$. Each
forbidden tuple becomes a permissible offer at its row. If the
lemma fails there is a model of $\IE$ and a list of $m$ correct
pairs defeating all these offers. Otherwise completeness in the
definitional expansion gives \eqref{eq:game}. Thus all the finite demands hold.

\sh{What the generated substructure sees}
By compactness there is an expanded model $N$ satisfying every demand.
In the language of the expansion \emph{before} naming the data,
let $K$ be the substructure generated by $p$ and the entries
of all standard-indexed answers. Two facts about $K$
are important.

First, $K$ agrees with $N$ on $E_r,U_r$ formulas with parameters in
$K$. For a true existential block in $N$, choose its entries successively,
leaving the remaining entries existentially quantified. The least
witness functions place the tuple in $K$. Agreement on the suffix
gives the downward direction. Upward agreement follows by transferring
the witnessing tuple, and duality treats universal blocks. Induction
on the blocks starts with quantifier-free agreement.

Second, $K\models\IE$. The semiring laws hold by closure, including
the law of differences. If a progressive $E_r$ predicate true at zero
failed at $a$ in $K$, take the greatest solution up to $a$ in $N$.
This element lies in $K$ by closure. Agreement places it strictly
below $a$, and progress supplies a larger solution, a contradiction.
By our hypothesis on the theories we have $K\models IE_{r+1}$.

\sh{A predicate that would define the standard cut}
In $K$ let $\Theta(t)$ assert
\[
  t\le n\ \land\ \exists\bar W<H\ \forall i<t\
  \bigl(\bar X[i]<b\ \land\ \bar W[i]<b\ \land\
  R(\bar X[i],\bar W[i])\bigr),
\]
where brackets denote the tuple of residues at row $i$. To see that $\Theta$ is $E_{r+1}$,
universally quantify the row, the quotients and remainders for
$\bar X,\bar W$, bounding each quotient and remainder by its respective
table. Use the division equations and remainder inequalities as
antecedents. Existence and uniqueness of division make the check exact.
The leading universal block of $R\in U_r$ merges with these checks.

Every standard $h$ satisfies $\Theta$. At zero use zero tables.
For $h>0$ the first $h$ answer tuples are in $K$. Construct their
tables in $K$ with the actual $D,H$ using the selector calculation.
In particular $D/h!$ belongs to $K$ by closure under division, so
the divisibility needed for this calculation holds in $K$.
The congruences, bounds and agreement for $R$ certify those rows.

Conversely, suppose $t$ exceeds every standard integer and $\bar W$
witnesses $\Theta(t)$ in $K$. The coordinates of $\bar W$ are values
of terms using only finitely many answer generators. Choose standard
$j$ greater than every index so used, taking $j=0$ if none occur.
The entries of row $j$ are obtained by remainders, hence by terms
in the public data and strictly earlier answers. Since $j<t$, these
terms answer row $j$ correctly in $K$, and therefore in $N$. This
violates a demand.

In a discretely ordered nonnegative semiring every element below a
standard numeral is standard, by an external finite induction. Thus
$\Theta$ defines exactly the standard cut. It contains zero, is
progressive and omits $n$. This contradicts $K\models IE_{r+1}$.
\end{proof}

\section{One suffix for every question}\label{sec:suffix}
We now use Buss's choice of a shortest successful prefix
\cite[Lemmas~3 and~4]{Buss}. The questions beyond that prefix will
be the advice.

Take the lists of Lemma~\ref{games}. For $0\le \ell<m$ let
$s=(\bx_{\ell+1},\ldots,\bx_{m-1})$. With these questions fixed, write
\[
 P_\ell(b,s)\ \equiv\
 \forall(\bx_j,\bw_j)_{j\le \ell}<b\
   \left(\bigwedge_{j\le \ell}R(\bx_j,\bw_j)
                      \ \longrightarrow\ \bigvee_{j\le \ell}G_j\right).
\]
Questions in the suffix need not have answers. The test $P_\ell$ is
$U_{r+1}$, since $\neg R$ is $E_r$ and each $G_j$ admits a $U_{r+1}$
definition. At $\ell=m-1$ the suffix is empty and \eqref{eq:game} gives $P_\ell$.

\begin{lemma}\label{advice}
Choose the least $\ell$ admitting any suffix $s$ with $P_\ell(b,s)$, and
any such $s$. For every $\bx\in[b]^d$, putting $\bx_\ell=\bx$, we have
\begin{equation}\label{eq:cert}
 \neg S_b(\bx)\ \longleftrightarrow\
 \exists(\bx_j,\bw_j)_{j<\ell}<b\
 \left(\bigwedge_{j<\ell}R(\bx_j,\bw_j)
                  \ \land\ \bigwedge_{j\le \ell}\neg G_j\right).
\end{equation}
The right hand side is $E_{r+1}$.
\end{lemma}
\begin{proof}
Suppose $\bx$ has no answer. If $\ell>0$, then $P_{\ell-1}(b,(\bx,s))$
fails by minimality. Take the earlier correct pairs witnessing its
failure. If $\ell=0$ take the empty list. Every proposal at step $\ell$
necessarily fails, giving the certificate in \eqref{eq:cert}.

Conversely, if $\bx$ had a correct answer, append it to the earlier
pairs in the certificate. No $G_j$ for $j\le \ell$ changes, because
none can read the reply at position $\ell$. This contradicts $P_\ell(b,s)$.
The complexity follows from $R\in U_r$ and $G_j\in D_{r+1}$.
The least index is taken in a fixed standard list, so this is a
finite case argument in the theory.
\end{proof}

\sh{The two-question case}
If some fixed second question $y_*$ makes the first offer correct
on all yes questions $x$, then $\neg S_b(x)$ is just failure of the
first offer at $(x,y_*)$. Otherwise for each second question $y$
there exists a yes question $x$ defeating the first offer. To certify
a no answer at $y$, give $x$ and its correct answer $w$ and check
failure of both offers at $(x,y,w)$. The certificate may vary with
$y$. A single suffix, possibly empty, works on the whole box.

This difference between advice and certificates is essential.
Only the suffix must be retained for use under another quantifier.
No list of certificates indexed by the entire box is needed.

\section{From local representations to a uniform level}\label{sec:global}
The passage from a single box to induction follows Buss
\cite[Lemma~5 and Theorem~6]{Buss}. We track which data determine
the next box, since this matters when we remove the advice.

\sh{The invariant}
For each bounded formula $A(\bx)$ we construct a fixed finite
family of $E_{r+1}$ formulas, usable at every $a\ge2$,
$A^*_\lambda(\bx,a,s)$. The index $\lambda$ records the successive
choices of the index $\ell$ in Lemma~\ref{advice}. We call these indices
\emph{tags}. The tuple $s$ consists of the corresponding suffixes.
At any stage $i$, the game and its box bound $b_i(a)$ may depend
on the earlier tags. Once those tags are fixed, $b_i(a)$ is a
polynomial in $a$ alone.

A choice $(\lambda,s)$ is admissible if $s_i<b_i(a)$ at each
stage $i$ and
\begin{equation}\label{eq:good}
 P^i_{\lambda_i}(b_i(a),s_i),\qquad
 \bigwedge_{j<\lambda_i}
      \neg\exists s'<b_i(a)\ P^i_j(b_i(a),s').
\end{equation}
Tuple notation in this display allows the arity to depend on the
tag. All discrete choices can be handled by separate formulas.
For each $a\ge2$, the theory $\IE$ proves that admissible choices exist and, for
\emph{each} such choice, the simultaneous equivalence
\[
            \forall\bx<a\quad
                   \bigl(A(\bx)\ \longleftrightarrow\
                    A^*_\lambda(\bx,a,s)\bigr).
\]

\sh{Induction on formulas}
Atomic formulas use no advice. For conjunction and disjunction
concatenate the advice and merge blocks. For $\exists y\le t(\bx)$
choose a polynomial $a'(a)$ greater than $t(\bx)$ throughout the box
and at least $a$. Apply the invariant to the inside formula at $a'$,
then prefix the bounded existential. The same advice works for all $y$.

For negation, fix the old tags. Put the inside representation in
the form $\exists\bw<b\ R(\bx,a,s,\bw,b)$ with $R\in U_r$,
inserting the original guards. Choose a polynomial $b=b(a)$
larger than $a$, all possible old suffix entries and all witness
bounds on the resulting box. If $b$ occurs as a parameter in $R$, it is also
public in the game and held fixed. Treat $(\bx,a,s)$ as the question, so
the new game works simultaneously for all the old suffix values.
Lemmas~\ref{games} and~\ref{advice} apply to this one relation.
Append its tag and suffix with \eqref{eq:good}, and use
\eqref{eq:cert} as
the new representation. The new box size is independent of the
\emph{values} of all previous suffixes. Universal quantification
follows by negation.

\sh{Induction in the arithmetic theory}
Given an induction endpoint $c$ and parameters, choose $a$ above all
of them and fix admissible advice for the entire interval $[0,c]$.
Suppose the original predicate contains zero and is
progressive. Apply $IE_{r+1}$, available by hypothesis, to
\[
                 x\le c\ \longrightarrow\ A^*_\lambda(x,\bar u,a,s).
\]
Its base case and all steps below $c$ follow by the simultaneous
equivalence, and for $x\ge c$ the guard at $x+1$ is false. Thus $A(c,\bar u)$ holds. Generalizing over $c$ and
the parameters proves $\IE=\T$.

\sh{Eliminating advice}
We use the minimality test from the proof of Buss's Theorem~7
\cite{Buss}. Take $a=2+\sum x_i$. For each tuple of tags guess the suffixes
and require all the positive $P$ tests in \eqref{eq:good} and $A^*_\lambda$.
Each $P$ has a $U_{r+1}$
definition. The leading existential block also absorbs the first
block of $A^*_\lambda$, so the resulting test is $E_{r+2}$. Conjoin, \emph{outside} the existential quantifiers
for the suffixes, the negative tests in \eqref{eq:good}. Each is the negation
of an $E_{r+2}$ predicate. This is legitimate because their boxes
depend only on $a$ and the tags. Taking the finite disjunction over
tag tuples gives a Boolean combination of $E_{r+2}$ formulas, hence an
$E_{r+3}$ formula. All choices of formulas and tags were made
independently of the model. This proves Theorem~\ref{main}.

\section{When a finite basis exists}\label{sec:finite}

\begin{corollary}\label{finite}
The following are equivalent.
\begin{enumerate}
\item $\T$ is finitely axiomatizable.
\item $\IE=IE_{r+1}$ for some $r\ge1$.
\item $\IE=\T$ for some $r\ge1$.
\end{enumerate}
Thus either all inclusions $IE_r\subseteq IE_{r+1}$ for $r\ge1$
are strict, or the first equality reaches $\T$.
\end{corollary}

\begin{proof}
The compactness argument in Corollary~\ref{wilkie} gives
$(1)\Rightarrow(2)$. Theorem~\ref{main} gives $(2)\Rightarrow(3)$.
For $(3)\Rightarrow(1)$ use the finite theory $J_r$ constructed
below from Lemma~\ref{eval}. It satisfies
\[
                   IE_{r+1}\vdash J_r,\qquad J_r\vdash\IE .
\]
If $\IE=\T$, then $\T\vdash J_r$ and $J_r\vdash\T$.
\end{proof}

\sh{Prior work}
Paris and Dimitracopoulos obtained a $\Pi_1$ sentence $\sigma_r$
with $\T\vdash\sigma_r$ and $\sigma_r\vdash\IE$ for each $r$.
We cite this via Kaye's proof of Proposition~6.3 \cite[p.~36]{Kaye}
and Borrego-D\'iaz \cite[Result~1.3]{BD}. Both refer to
Dimitracopoulos's thesis \cite{Dimitra}. Borrego-D\'iaz explicitly
notes the finite-basis consequence.

\sh{Construction of the finite theory}
Here we do not assume adjacent equality. Let $J$ be the finite base
with division with remainder for positive divisors. By the argument
of Section~\ref{sec:game}, $\IE$ proves $J$.

\begin{lemma}\label{eval}
There is a single $U_{r+1}$ formula $F_r(x,\bar p)$ such that for every
$E_r$ formula $\varphi(x,\bar u)$ there is a tuple of ordinary terms
$\bar p_\varphi$ with
\[
 J\vdash x\le c\ \longrightarrow\
 \bigl(\neg\varphi(x,\bar u)\leftrightarrow
       F_r(x,\bar p_\varphi(c,\bar u))\bigr).
\]
\end{lemma}

\begin{proof}
Write $\neg\varphi$ with $r$ blocks starting universally. On $x\le c$,
use a term $b=b(c,\bar u)$ to put all moves in the same box $[b]$,
retaining the original guards in the open matrix. Take $b$ large
enough also to contain all free inputs.

\sh{Moves and instructions}
Each block is represented by one table $Y_i\le H$. Read entries by
the remainders of Section~\ref{sec:terms}, replacing each move entry
at least $b$ by zero. Every table therefore determines a box move.
We will choose $D,H$ so that every box move is represented.

Compile the guarded open matrix into a straight-line program.
Its instructions are constants $0,1$, input reads, $+,\cdot$,
comparisons, and Boolean gates on bits. An input read takes the
distinguished $x$, a coordinate from a table of the remaining free
inputs, or a coordinate from one of the $r$ move tables. Thus the
instruction set is fixed once $r$ is fixed. The parameters $\bar p$
consist of $b,D,H$, the free-input table, a program length $L$,
and a fixed number of tables giving the opcode and operand indices
at each row. Only move entries are clipped.

\sh{Checking a computation}
For $e=0,1$, let $B_e$ assert that $L>0$ and there is a table
$V\le H$ of gate values satisfying every instruction, with output
$e$ at the row $i+1=L$. Universally quantify $i<L$ and the quotients
and remainders for the fixed number of table reads per instruction.
A read of $C$ at index $j$ uses $q,v\le C$ and the guard
\[
                     C=q(1+(j+1)D)+v,\qquad v<1+(j+1)D .
\]
Put all read guards in the antecedent of the row check. Even if
$j$ comes from another read, all these variables can be quantified
in the same block. Division gives unique values satisfying the guards.
The consequent is a fixed finite case split. For example, an addition
at row $i$ with operands $j,k$ requires $j,k<i$ and
$V[i]=V[j]+V[k]$, where brackets denote the corresponding read
values. Other gates use the analogous open checks. This makes
$B_e$ an $E_2$ formula.

After the $r$ table moves use $B_1$ if the last move is existential
and $\neg B_0$ if it is universal. The first verification block merges
with that move. This gives one $U_{r+1}$ formula $F_r$.

\sh{Supplying parameters by terms}
For the fixed standard program take a polynomial $P(c,\bar u)$
majorizing $b$, all instruction fields, and all gate values on
the box. Such a polynomial is obtained by going through the finite
program outside $J$. Fix standard $m$ larger than every move arity,
the number of free parameters and the program length. Set
\[
                  D=m!(P+1),\qquad H=(1+mD)^m .
\]
Supply $L$ by a numeral. For the instruction and free-input tables
use the unreduced selector sums from Section~\ref{sec:terms} with
zero padding to $m$ rows. They are terms in $c,\bar u$ and need no
bound $H$. For quantified tables, division reduces the sums below
$H$. This represents every box move and every actual gate computation.

Unroll the standard number of instructions in $J$. For each tuple of
moves the gate equations force the actual value at each row from
the preceding rows, and the calculation just given supplies a table
of those values. Thus $B_1$ and $\neg B_0$ agree and both express
truth of the matrix. Every table decodes to a box move and every
box move can be played. A finite induction outside $J$ through the
$r$ blocks proves the asserted equivalence. There is no assertion
about correct evaluation of nonstandard programs.
\end{proof}

Let $J_r$ consist of $J$ and the single universally closed induction
instance for the predicate
\[
                   x\le c\ \longrightarrow\ \neg F_r(x,\bar p).
\]
This predicate is $E_{r+1}$ after prenexing, so $IE_{r+1}$ proves
$J_r$. For any $\varphi\in E_r$ substitute $\bar p_\varphi(c,\bar u)$
in the instance. The parameters are held fixed as $x$ varies.
Lemma~\ref{eval} gives induction for $\varphi$ up to $c$.
Generalizing over the endpoint proves $J_r\vdash\IE$, as claimed.

\section{Scope of the formal verification}\label{sec:status}
The Lean~4.36.0 development \cite{Lean} collects its nine main results in
\href{https://github.com/coharuhi/arithmetic/blob/92e27df1b6ec4d2bab6f9156ffd2bfe32f13534d/lean/FiniteBasis/Statements.lean}{\texttt{Statements.lean}}
in the namespace \texttt{FiniteBasis.BA.FO}. The links below open the
\href{https://coharuhi.github.io/arithmetic/}{proof browser}.

\sh{Adjacent induction levels}
\href{https://coharuhi.github.io/arithmetic/\#FiniteBasis.BA.FO.adjacentCollapse}{\texttt{adjacentCollapse}}
assumes $r>0$ and that every arithmetic model of $IE_r$ satisfies
$IE_{r+1}$. It proves equivalence of the $IE_r$ scheme and full
bounded induction in every arithmetic structure. Each prenex block
has a fixed finite width. The theorem \texttt{finiteParameters}
recovers a finite list of parameters even when the ambient
interpretation names every element of the model.

\sh{The quantifier bound}
\href{https://coharuhi.github.io/arithmetic/\#FiniteBasis.BA.FO.collapseAt}{\texttt{collapseAt}}
gives an $E_{r+3}$ definition of a bounded formula in each fixed model
of $\IE$ under adjacent entailment, with the same free variable type.
The representing formula may depend on the model. This suffices
for Corollary~\ref{wilkie}. The stronger uniform Boolean representation
of Section~\ref{sec:global} and the explicit finite theory of
Section~\ref{sec:finite} lie outside the formalization.

\sh{Wilkie's implication}
\href{https://coharuhi.github.io/arithmetic/\#FiniteBasis.BA.FO.wilkieEquality}{\texttt{wilkieEquality}}
assumes that a finite list of first-order sentences axiomatizes
bounded induction over the arithmetic base. Those sentences may have
unbounded quantifiers. The conclusion chooses one $d$ before the
arity $n$ and proves $\Delta_0(\N^n)=E_d(\N^n)$ for all $n$.
\href{https://coharuhi.github.io/arithmetic/\#FiniteBasis.BA.FO.noncollapse}{\texttt{noncollapse}}
gives the contrapositive for unary languages. The identification with
the machine hierarchy and the passage between semantic consequence
and derivability by first-order soundness and completeness are
external to the formalization.

\sh{Differences in the proofs}
Lean uses a restricted ultrapower of one model, with term-bounded
functions having $E_{r+1}$ graphs. Bounded choice gives transfer
through level $r$. Failure of finite offers would define the standard
cut there. Lean bounds unreduced selector sums separately for each
finite diagram. A second ultraproduct with varying factors proves
\texttt{cutoff} for arbitrary finite lists of axioms.

\sh{Reproducibility}
The \href{https://github.com/coharuhi/arithmetic/tree/92e27df1b6ec4d2bab6f9156ffd2bfe32f13534d/lean}{source snapshot \texttt{92e27df}}
contains the toolchain specification, separate type checks and the
script \texttt{verify.sh}. The
\href{https://github.com/coharuhi/arithmetic/actions/runs/51064737744}{verification run}
checks the exported proofs with Lean's kernel and the independent
checker \href{https://github.com/ammkrn/nanoda_lib}{Nanoda}.
The audited theorems use at most \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\pdfbookmark[1]{Acknowledgments and disclosure}{acknowledgments}
\section*{Acknowledgments and disclosure}
We thank Erfan Khaniki for raising Wilkie's implication on
MathOverflow and Emil Je\v r\'abek for identifying the advice
obstruction and raising the possibility of adapting Buss's argument
\cite{Khaniki,Jerabek}.

The author chose the problem and directed the project. An OpenAI model
developed the arguments, wrote the Lean proofs and manuscript, and
assisted with the literature search.
Anthropic Claude gave feedback on the manuscript. Claude and Google
Gemini also commented on earlier work in the broader project.
Independent review of the formal statements and the arguments
outside Lean is welcome.

\clearpage
\pdfbookmark[1]{References}{references}
\end{document}